\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Strict locality constraints on nonlinear fermionic thermal reservoirs},pdfauthor={Mark Gladden},pdfsubject={CXS61-12n research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\theoremstyle{definition}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\D}{\mathcal D}
\newcommand{\Lgen}{\mathcal L}
\newcommand{\C}{\mathbb C}

\newcommand{\I}{\mathbf 1}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\av}[1]{\langle #1\rangle_N}
\newcommand{\ex}[1]{\langle #1\rangle_\rho}
\newcommand{\dd}{\mathrm d}
\title{Strict locality constraints on nonlinear\\fermionic thermal reservoirs}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Nonlinear local noise cannot stabilize the Gibbs state of a dispersive free-fermion chain at finite positive temperature when its support is too short. On the full Fock space, we show that any stationary GKSL generator represented by jumps on at most $r$ consecutive CAR sites has only scalar jumps if $N>7(r-1)+3$. The jumps may have arbitrary algebraic degree, their supports may overlap inhomogeneously, and the coherent Hamiltonian is unrestricted. A positive occupation identity also gives a same-range linear Gaussian replacement whenever a faithful, translation-invariant, gauge-invariant one-band Gaussian target is stationary under nonlinear local noise. At half filling, a finite-range charge yields a sharp local stationary-state error exponent $2r-1$ at high temperature. This approximation theorem applies to a class defined after centering the jumps, with the resulting coherent Hamiltonian commuting with the witness; it is not an unrestricted coherent-control bound. Established XXZ charges continue the strict local positivity to a high-temperature, small-interaction interval for each fixed $r$, uniformly in large rings and with arbitrary coherent control. At $\beta t=1$, nearest-neighbor density coupling $u=1/2$ and next-neighbor coupling $\lambda=1/10$, an eight-site polynomial witness excludes all nonscalar single-site or adjacent-pair CAR jumps, even with arbitrary coherent control. An explicit finite perturbation neighborhood is also certified. Both finite certificates are reconstructed from physical operators by independent implementations. The results concern strictly supported autonomous system-only reservoirs, not quasi-local samplers or general spin-local baths.
\end{abstract}
\vspace{0.8em}]

\section{Introduction}\label{sec:intro}
A local thermal reservoir is often modeled by a sum of completely positive noise processes supported on small neighborhoods. For a hopping fermion chain, the equilibrium mode occupations vary continuously with momentum. Linear finite-range reservoirs can only realize occupations built from finite trigonometric rate polynomials. The question addressed here is whether arbitrary many-fermion operators on the same neighborhoods remove that restriction.

For the free Gibbs targets considered below, nonlinear jumps do not remove this restriction. At a Gaussian target, each nonlinear jump has positive graded gain and loss intensities. Their Fourier degrees depend on its spatial interval, not on its algebraic degree. Exact stationarity imposes a relation between those intensities even when the dynamics itself is non-Gaussian and the coherent Hamiltonian is arbitrary. A finite sampling argument then excludes the Fermi--Dirac odds of a nonconstant nearest-neighbor dispersion on sufficiently large rings.

Several parts of this setting have established precedents. Gaussian maps and their complete-positivity constraints are developed by Bravyi~\cite{bravyi} and Dierckx, Fannes, and Pogorzelska~\cite{dierckx}. Kraus and Osborne's Gaussian variational projection reproduces covariance derivatives of arbitrary Markovian dynamics~\cite[Theorem~1 and Eq.~(7)]{kraus}. In the gapped finite-range quasifree setting, Zhang and Barthel obtain rational steady covariance symbols~\cite[Eq.~(7)]{zhang}, with a wider covariance treatment in Ref.~\cite{barthel}. Our reduction concerns a weaker, target-specific question than a positive Gaussian tangent realization: existence of a stationary generator with the same maximal interval length. It does not preserve the individual bath patches or covariance dynamics.

The positive charge witness used for the quantitative and interacting results belongs to the established framework of completely positive local passivity~\cite[Definition~1 and Theorem~1]{alhambra}. The cancellation of arbitrary coherent control at a target-commuting observable is an instance of coherent stabilizability~\cite[Proposition~1]{linowski}. We use these mechanisms to construct short-density witnesses with strict positivity on the entire supported operator cone. The XXZ hierarchy and the high-temperature Gibbs response estimate are external mathematical inputs, respectively from Refs.~\cite{grabowski,kliesch}.

Section~\ref{sec:exact} proves the nonlinear exact obstruction. Section~\ref{sec:replacement} establishes stationary Gaussian replacement. Sections~\ref{sec:witness} and~\ref{sec:error} construct the witness and prove the sharp local error law in the centered coherent class. Section~\ref{sec:interaction} treats integrable interactions. Section~\ref{sec:polynomial} supplies a finite-size extension outside the nearest-neighbor XXZ charge construction. A degree-four polynomial of the actual Hamiltonian separates the full two-site noise cone at a target with next-neighbor density interactions. Appendix~\ref{app:certificate} records the now-replayed inherited eight-site certificate. Neither finite certificate is extrapolated to larger rings.

\section{Model and locality}\label{sec:model}
Let $c_x,c_x^\dagger$, $x\in\mathbb Z/N\mathbb Z$, generate the canonical anticommutation relations (CAR), on the full $2^N$-dimensional Fock space. For $N\ge3$, set
\begin{equation}\label{eq:freeH}
H=\mu\sum_x n_x-t\sum_x(c_x^\dagger c_{x+1}+c_{x+1}^\dagger c_x),
\end{equation}
where $t\ne0$, $n_x=c_x^\dagger c_x$, and $\rho_\beta=Z^{-1}e^{-\beta H}$ with $0<\beta<\infty$. Its Fourier modes and occupations are
\begin{equation}\label{eq:thermal}
\begin{aligned}
c_k&=N^{-1/2}\sum_xe^{-ikx}c_x,\qquad k=2\pi j/N,\\
\epsilon(k)&=\mu-2t\cos k,\quad
f(k)=(1+e^{\beta\epsilon(k)})^{-1}.
\end{aligned}
\end{equation}
The state is faithful, even under total parity, and a product of independent mode states.

We study autonomous generators
\begin{equation}\label{eq:gksl}
\begin{aligned}
\Lgen(\sigma)&=-i[K,\sigma]+\sum_\alpha D[L_\alpha](\sigma),\\
D[L](\sigma)&=L\sigma L^\dagger-\tfrac12\{L^\dagger L,\sigma\}.
\end{aligned}
\end{equation}
We write $\D=\sum_\alpha D[L_\alpha]$ for the collective dissipator in the representation under discussion, and $\D^\dagger$ for its trace adjoint.
The Hermitian $K$ need not equal the Hamiltonian defining the target. A jump has interval length at most $r$ if it belongs to the CAR algebra of a cyclic interval with at most $r$ sites. Rates are absorbed into the jumps. We require existence of such a GKSL representation; a sparse decomposition into local terms that are not separately completely positive is insufficient.

Every supported operator is allowed, including nonlinear, non-Hermitian and mixed-parity operators. We assume neither translation invariance of the generator nor detailed balance, uniqueness, a gap, number conservation, or separate stationarity of its terms. Fermionic locality is essential: an odd spin operator can have a long Jordan--Wigner string. No assertion about all spin-local reservoirs follows.

A cyclic window of length $s\le N$ is $B=x+\{0,\ldots,s-1\}$ modulo $N$, including windows crossing site zero. Every maximum over windows $|B|=s$ below ranges over this family. A restriction to the CAR algebra of $B$ is represented by a density matrix $\sigma_B$. We use $\norm{\sigma_B-\rho_B}_1$, without the factor $1/2$ conventionally included in trace distance. These are fermionic subsystem distances, not arbitrary spin-window distances under a fixed Jordan--Wigner ordering.

\section{The exact nonlinear obstruction}\label{sec:exact}
\begin{theorem}[Free Gibbs obstruction]\label{thm:free}
Suppose every jump in \eqref{eq:gksl} is supported on a CAR interval of at most $r<N$ sites, and
\begin{equation}\label{eq:size}
N>7(r-1)+3.
\end{equation}
If $\Lgen(\rho_\beta)=0$ for the target \eqref{eq:freeH}, every jump in that representation is scalar. Hence the dissipator vanishes and $[K,\rho_\beta]=0$. There is no restriction on $K$.
\end{theorem}
The constant in \eqref{eq:size} is a conservative sampling bound. Its consequence is that any nonzero exact dissipator must contain a jump with an interval length proportional to $N$. This is a statement about strict support, not the size of a spatial tail or the accuracy of an approximation.

\subsection{A positive occupation identity}
Let $\Pi=(-1)^{\sum_xn_x}$. Averaging a stationary generator with its parity conjugate preserves stationarity at an even target. Each jump becomes its even and odd pieces,
\begin{equation}
L_e=(L+\Pi L\Pi)/2,\qquad L_o=(L-\Pi L\Pi)/2,
\end{equation}
and its averaged dissipator is $D[L_e]+D[L_o]$. Both pieces retain the same support. It suffices to show that every homogeneous even piece is scalar and every odd piece vanishes.

For a homogeneous jump let $\eta=1$ for even parity and $\eta=-1$ for odd parity. For a canonical annihilator $a$, define
\begin{equation}\label{eq:graded}
q_L(a)=La-\eta aL,\qquad z_L(a)=La^\dagger-\eta a^\dagger L.
\end{equation}
The auxiliary map on odd operators
\begin{equation}
T_L(O)=\eta L^\dagger OL-\tfrac12\{L^\dagger L,O\}
\end{equation}
is not the physical Heisenberg generator for an odd jump. Direct multiplication gives
\begin{equation}\label{eq:product}
D[L]^\dagger(a^\dagger a)=T_L(a^\dagger)a+a^\dagger T_L(a)+q_L(a)^\dagger q_L(a).
\end{equation}
There is a companion formula for $aa^\dagger$ with $z_L(a)^\dagger z_L(a)$.

For an independent Gaussian mode with occupation $f$, its two occupation blocks give, for any operator $O$,
\begin{equation}\label{eq:ibp}
\begin{aligned}
\ex{a^\dagger O}&=f\ex{\{a^\dagger,O\}},\\
\ex{Oa^\dagger}&=(1-f)\ex{\{a^\dagger,O\}}.
\end{aligned}
\end{equation}
For example, choose the mode as the first Fock factor, so $a=\left(\begin{smallmatrix}0&I\\0&0\end{smallmatrix}\right)$ and $\rho=\operatorname{diag}(1-f,f)\otimes\rho_{\rm rest}$. If $O_{01}$ is the upper off-diagonal block of $O$, the three traces in \eqref{eq:ibp} are respectively $f\Tr(\rho_{\rm rest}O_{01})$, $(1-f)\Tr(\rho_{\rm rest}O_{01})$, and $\Tr(\rho_{\rm rest}O_{01})$. No linearity or locality assumption on $O$ enters. Summing \eqref{eq:product} over jumps yields $2f\Rea v+P$, where
\begin{equation}
\begin{aligned}
v&=\sum_\alpha\ex{\{a^\dagger,T_{L_\alpha}(a)\}},\\
P&=\sum_\alpha\ex{q_{L_\alpha}(a)^\dagger q_{L_\alpha}(a)},\\
Q&=\sum_\alpha\ex{z_{L_\alpha}(a)^\dagger z_{L_\alpha}(a)}.
\end{aligned}
\end{equation}
The hole equation is $2(1-f)\Rea v+Q$. Their sum is zero because $a^\dagger a+aa^\dagger=\I$. Eliminating $v$ proves
\begin{lemma}[Positive gain and loss]\label{lem:gainloss}
At a Gaussian target with independent mode $a$,
\begin{equation}\label{eq:gainloss}
\Tr\rho\D^\dagger(a^\dagger a)=(1-f)P-fQ.
\end{equation}
The dynamics need not preserve Gaussian states. For mixed-parity jumps the same expectation is the sum for their homogeneous parts, since parity-odd cross terms have zero expectation.
\end{lemma}

\subsection{Spatial support bounds the rate degree}
For a jump on a lifted interval $x_\alpha+\{0,\ldots,r-1\}$, its graded derivatives vanish off that interval. At grid momenta,
\begin{equation}\label{eq:fourierderivative}
q_{L_\alpha}(c_k)=\frac{e^{-ikx_\alpha}}{\sqrt N}\sum_{d=0}^{r-1}e^{-ikd}q_{\alpha d}.
\end{equation}
The common phase disappears in the squared expectation. Thus $P(k)$, and likewise $Q(k)$, extends to a real nonnegative trigonometric polynomial of degree at most $D=r-1$. This positivity holds at all real angles: the extension is an expectation of a squared operator polynomial. Wrapped intervals must be lifted to consecutive offsets before taking this extension.

Since $[\rho_\beta,n_k]=0$, cyclicity gives
\begin{equation}\label{eq:coherent}
\Tr\rho_\beta i[K,n_k]=0
\end{equation}
for every $K$. Stationarity and \eqref{eq:gainloss} therefore require
\begin{equation}\label{eq:ratio}
P(k)=e^{-\beta\mu+2\beta t\cos k}Q(k).
\end{equation}
This equality is a consequence of stationarity, not a detailed-balance assumption.

\subsection{A finite sampling lemma}
\begin{lemma}\label{lem:sampling}
Let $P,Q\ge0$ be trigonometric polynomials of degree at most $D$. If $a\ne0$ and
\begin{equation}
P(\theta_j)=e^{a\cos\theta_j+b_0}Q(\theta_j)
\end{equation}
at $M>7D+3$ distinct angles, then $P=Q=0$.
\end{lemma}
\begin{proof}
If one polynomial is zero identically, the other has more than $2D$ zeros and is also zero. Otherwise each has at most $D$ distinct circle zeros, because a zero of a nonnegative real trigonometric polynomial has even multiplicity. At least $M-D$ sampled equalities are positive. Remove the union of the zero sets from $[0,2\pi)$, leaving at most $2D+1$ intervals. On each interval define
\begin{equation}
g=\log P-\log Q-a\cos\theta-b_0.
\end{equation}
Rolle's theorem produces at least $M-3D-1$ distinct zeros of $g'$. Its numerator
\begin{equation}
S=P'Q-PQ'+a\sin\theta\,PQ
\end{equation}
has degree at most $2D+1$, so if nonzero it has at most $4D+2$ zeros, a contradiction. If $S\equiv0$, then on a nonempty interval $P/Q=C e^{a\cos\theta}$. Analytic continuation in $z=e^{i\theta}$ equates a rational Laurent function to $C\exp[a(z+z^{-1})/2]$. The essential singularity at zero excludes this alternative.
\end{proof}
Apply the lemma to \eqref{eq:ratio}. Positivity of the summands and faithfulness of $\rho_\beta$ force every graded derivative at every mode to vanish. Fourier inversion gives the corresponding site identities. An even operator commuting with all CAR generators is scalar. An operator anticommuting with all Majoranas is proportional to total parity; that direction is even, so a parity-odd operator with this property is zero. Reversing the parity split proves Theorem~\ref{thm:free}.

The faithfulness, nonzero hopping, and finite positive temperature hypotheses cannot simply be dropped. At infinite temperature equal local gain and loss fix the maximally mixed state. Fixed-particle-number targets do not have the independent-mode factorization used in \eqref{eq:ibp}. Auxiliary degrees of freedom and time-dependent protocols require separate realization models.

\section{Same-range Gaussian replacement}\label{sec:replacement}
\begin{theorem}[Stationary reachability]\label{thm:replacement}
Let $\rho$ be a faithful translation-invariant gauge-invariant Gaussian state with one fermion mode per cell on a one-dimensional ring. Suppose it is stationary for a generator represented by jumps on intervals of length at most $r$. Then it is stationary for a translation-invariant generator with linear gain and loss jumps of interval length at most $r$. If the original dissipator is nonzero, the replacement can be chosen nonzero.
\end{theorem}
\begin{proof}
In momentum space $\rho$ is an independent-mode product with $0<f(k)<1$. The preceding occupation identity and degree argument give nonnegative degree-$(r-1)$ polynomials satisfying
\begin{equation}\label{eq:replacementbalance}
(1-f(k))P(k)=f(k)Q(k).
\end{equation}
Scalar Fej\'er--Riesz factorization gives polynomials $p,q$ of degree at most $r-1$ with $P=|p|^2$, $Q=|q|^2$. Translate the associated finite linear creation and annihilation filters over the ring, choosing the creation-coefficient convention to give gain rate $P(k)$ and loss rate $Q(k)$. Fourier diagonalization of their Kossakowski matrices gives independent mode gain/loss dissipators. Equation~\eqref{eq:replacementbalance} fixes each mode state, hence fixes their Gaussian product. A coherent part diagonal in the occupations may be added.

If both rate polynomials vanished on every allowed mode, faithfulness would force all original graded derivatives to vanish, hence all original jumps to be scalar. A nonzero original dissipator therefore yields a nonzero replacement.
\end{proof}
The replacement preserves stationary-state reachability. It does not preserve nonlinear transients, individual bath patches, the full covariance derivative, or rates. It uses the classical scalar spectral factorization theorem, not a new factorization result.

If $P(k)+Q(k)>0$ on every grid mode, the linear replacement is primitive. If the original generator is primitive and its coherent Hamiltonian commutes with every $n_k$, this strict positivity follows: at a zero total rate, each homogeneous jump commutes with $n_k$, so that occupation is conserved. An arbitrary coherent Hamiltonian can remove this conservation law, and no transfer of primitivity is asserted in that case. We also make no size-dependent thermodynamic compactness claim here.

\section{A finite-range positive charge}\label{sec:witness}
For the quantitative results set $\mu=0$, take an even ring, and choose $t>0$. Write $H_0$ for this half-filled Hamiltonian. Put $b=\beta t$ and
\begin{equation}
\begin{gathered}
f(k)=\tfrac12(1+T_b(k)),\quad T_b(k)=\tanh(b\cos k),\\
\av{v}=\frac1N\sum_kv(k).
\end{gathered}
\end{equation}
Let $D=r-1$, $m=\lfloor D/2\rfloor$, and let $\ell_0$ be the smallest odd integer larger than $D$. Set $\ell_j=\ell_0+2j$, so $\ell_m=2D+1$.

\begin{theorem}[Constructive charge]\label{thm:witness}
For every fixed $r\ge1$ there is $b_r>0$ such that, for $0<b<b_r$ and all even $N\ge4r$, real coefficients define
\begin{equation}\label{eq:h}
h(k)=\sum_{j=0}^m a_j\cos(\ell_jk),\qquad a_m=(-1)^{D+1},
\end{equation}
with $\av{hT_b\cos(2dk)}=0$ for $1\le d\le m$. All degree-$D$ moments of $h$, and all nonconstant degree-$D$ moments of $hT_b$, vanish. Uniformly in these $N$,
\begin{equation}\label{eq:deltalaw}
\begin{aligned}
H_h&:=\sum_j|a_j|=1+O_r(b^2),\\
\delta_{r,N}(b)&:=-\tfrac12\av{hT_b}\\
&=c_r b^{2r-1}(1+O_r(b^2))>0,\\
c_r&=\frac{[(r-1)!]^2}{4(2r-2)!(2r-1)!}.
\end{aligned}
\end{equation}
For $W_h=\sum_kh(k)n_k$ and any interval-$r$ jumps,
\begin{equation}\label{eq:drift}
\frac1N\Tr\rho_0\D^\dagger(W_h)=\delta_{r,N}(b) I,
\qquad I=\av{P+Q}.
\end{equation}
Here $\rho_0$ is the half-filled free Gibbs state.
\end{theorem}
Reflection removes sine moments. The half-period sign change of $h$ and $T_b$ removes the odd moments of their product. The remaining constraints form an $m\times m$ linear system. The following lemma proves nondegeneracy uniformly in ring size.

\begin{lemma}[Scaled Hankel system]\label{lem:hankel}
Write $\tanh x=\sum_{n\ge0}\tau_{2n+1}x^{2n+1}$. With the coefficients in \eqref{eq:h}, the moment system has a size-uniform analytic solution at sufficiently small $b$, and $a_j=O_r(b^{\ell_m-\ell_j})$ for $j<m$.
\end{lemma}
\begin{proof}
For $1\le d\le m$ and $0\le j\le m$, $s=\ell_j-2d$ is positive and odd. The leading term of the corresponding moment is
\begin{equation}\label{eq:momententry}
\av{T_b\cos(\ell_j k)\cos(2dk)}
=\frac{\tau_s}{2^{s+1}}b^s+O_r(b^{s+2}).
\end{equation}
The largest frequency in the leading product is $2\ell_j\le2\ell_m<N$, so its grid average equals its circle average. The remainders are uniform in $N$ because $|\cos k|\le1$ and the Taylor series is uniformly convergent in a fixed disk below its nearest pole.

Put $a_j=b^{\ell_m-\ell_j}x_j$ for $j<m$, divide row $d$ by $b^{\ell_m-2d}$, and reverse the rows by $d=m-i$, $0\le i<m$. Let $e=0$ for $D=2m$ and $e=1$ for $D=2m+1$. The leading square matrix is exactly
\begin{equation}\label{eq:hankelentry}
C_{ij}=\frac{(-1)^{i+j+e}}{4^{i+j+e+1}}\mu_{i+j+e},\quad
\mu_n=|\tau_{2n+1}|.
\end{equation}
The signs and powers of four factor into invertible row and column scalings. The remaining matrix is $(\mu_{i+j+e})$.

The classical partial fractions
\begin{equation}\label{eq:tanhpartial}
\frac{\tanh x}{x}=\sum_{q=0}^\infty\frac{2}{\pi^2(q+\tfrac12)^2+x^2}
\end{equation}
give $\mu_n=2\sum_{q\ge0}t_q^{n+1}$, with $t_q=[\pi^2(q+\tfrac12)^2]^{-1}$. Thus $\mu_n$ is the $n$th moment of the finite positive measure $\nu=\sum_q2t_q\delta_{t_q}$. For a nonzero polynomial $p$ of degree less than $m$,
\begin{equation}
\sum_{i,j}\bar p_i\mu_{i+j+e}p_j
=\int t^e|p(t)|^2\,\dd\nu(t)>0.
\end{equation}
Its infinitely many distinct positive atoms make both the ordinary and shifted Hankel matrices positive definite. The scaled finite-grid matrix is $C+O_r(b^2)$ uniformly in $N$, hence its inverse stays bounded for all sufficiently small $b$. Its right side is bounded under the same scaling. This proves the coefficient estimates. When $m=0$, there is no system to solve.
\end{proof}

To compute the leading constant, use the diagonal exponential Pad\'e polynomial
\begin{equation}\label{eq:pade}
p_D(y)=\sum_{j=0}^D\frac{(2D-j)!D!}{(2D)!j!(D-j)!}y^j,
\qquad q_D(y)=p_D(-y).
\end{equation}
Taylor cancellation gives
\begin{equation}\label{eq:paderesidual}
e^yq_D(y)-p_D(y)=(-1)^D\frac{(D!)^2 y^{2D+1}}{(2D)!(2D+1)!}+O(y^{2D+2}).
\end{equation}
For this computation only, divide $p_D(2b\cos k)$ and $q_D(2b\cos k)$ by their mean sum, so $\av{P+Q}=1$. The residual $E=(1-f)P-fQ$ is odd in $b$ and has leading term
\begin{equation}\label{eq:Eleading}
\begin{aligned}
E(k)={}&(-1)^{D+1}2^{2D-1}\frac{(D!)^2 b^{2D+1}}{(2D)!(2D+1)!}\cos^{2D+1}k\\
&+O_r(b^{2D+3}).
\end{aligned}
\end{equation}
The average of $\cos((2D+1)k)\cos^{2D+1}k$ is $2^{-(2D+1)}$ because $N>4D+2$. Lemma~\ref{lem:hankel} makes the lower coefficients of $h$ contribute only higher orders. Hence $\av{hE}$ gives \eqref{eq:deltalaw}.

For general rate polynomials,
\begin{equation}
E=\tfrac12(P-Q)-\tfrac12T_b(P+Q).
\end{equation}
The moment conditions annihilate the first term and all nonconstant coefficients of the second, giving $\av{hE}=\delta\av{P+Q}$. Summing the occupation identity proves \eqref{eq:drift}. Also $[\rho_0,W_h]=0$, so any $K$ has zero coherent expectation at this exact target.

The first witnesses are $h_1=-\cos k$ and $h_2=\cos3k$, with $\delta\sim b/4$ and $b^3/48$. The next leading constants are $1/2880$ and $1/403200$ for $r=3,4$. Figure~\ref{fig:drift} illustrates the uniform asymptotic construction at a fixed ring size; it is not used to prove invertibility or positivity.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{drift_scaling.pdf}
\caption{Deterministic high-precision evaluation of the exact moment system on $N=64$ sites for $r=1,\ldots,4$. The plotted quantity is $\delta_{r,N}(b)/(c_rb^{2r-1})$, which approaches one as $b\to0$. The $r=2,3,4$ curves nearly coincide; distinct line styles and staggered markers identify their unshifted data. These curves illustrate Theorem~\ref{thm:witness}; they do not certify an all-range value of $b_r$.}\label{fig:drift}
\end{figure}

\section{A sharp local error law in a centered class}\label{sec:error}
The distinction between exact and approximate targets matters. Arbitrary coherent control cancels against $W_h$ at $\rho_0$; it need not cancel at another stationary state. Scalar offsets in jumps also change the coherent Hamiltonian.

For $L=A+c\I$ with $\tau_S(A)=0$, where $\tau_S$ is normalized trace on the local algebra,
\begin{equation}\label{eq:centering}
\begin{aligned}
D[L]&=D[A]-i[H_c,\cdot],\\
H_c&=\tfrac i2(c^*A-cA^\dagger),\qquad
K_c=K+\sum_\alpha H_{c_\alpha}.
\end{aligned}
\end{equation}
Every coherent hypothesis below applies to $K_c$, after this centering. An uncentered presentation with $K=H_0$ does not by itself meet it.

For centered interval-$r$ jumps write
\begin{equation}
\lambda=\frac1N\sum_\alpha\norm{A_\alpha}_\infty^2,
\qquad m_r=(1+e^{2b})^{-r}.
\end{equation}
A free Gibbs restriction to at most $r$ sites has covariance eigenvalues between $(1+e^{2b})^{-1}$ and its complement, so its density matrix is at least $m_r\I$. The following estimates convert positive drift into a local state distance.

\begin{lemma}[Activity and support]\label{lem:activity}
For centered jumps and the witness of Theorem~\ref{thm:witness},
\begin{equation}\label{eq:activitybounds}
I\ge2m_r\lambda,\qquad
\norm{D[A_\alpha]^\dagger W_h}_\infty\le2rH_h\norm{A_\alpha}_\infty^2.
\end{equation}
Each latter operator is supported within a CAR interval of length $B=5r-2$.
\end{lemma}
\begin{proof}
Expand a homogeneous local operator in trace-orthonormal Majorana monomials, $A=\sum_J a_J\gamma_J$. Graded commutation with a Majorana is nonzero precisely when its index is in $J$, and the conversion between $c,c^\dagger$ and Majoranas gives
\begin{equation}\label{eq:majorana}
\tau_S\sum_{x\in S}(q_x^\dagger q_x+z_x^\dagger z_x)
=2\sum_{J\ne\varnothing}|J|\,|a_J|^2
\ge2\tau_S A^\dagger A.
\end{equation}
Apply this to the even and odd parts. Their traces add, and the even target kills the cross terms. Parseval gives the \emph{average} of the grid-mode intensities:
\begin{equation}\label{eq:parsevalactivity}
I=\frac1N\sum_{\alpha}\sum_{x\in S_\alpha}
\ex{q_{\alpha x}^\dagger q_{\alpha x}+z_{\alpha x}^\dagger z_{\alpha x}},
\end{equation}
where the expectation is in $\rho_0$ and the sum includes the homogeneous jump parts. For each original centered jump, $\rho_{0,S}\ge m_r\I$ and \eqref{eq:majorana} bound its site sum below by $2m_r\Tr_S A^\dagger A\ge2m_r\norm A_\infty^2$. Summing proves $I\ge2m_r\lambda$.

In real space,
\begin{equation}\label{eq:wreal}
W_h=\tfrac12\sum_j a_j\sum_x(c_x^\dagger c_{x+\ell_j}+c_{x+\ell_j}^\dagger c_x).
\end{equation}
For each harmonic at most $2r$ bonds have an endpoint in $S$. Each half-hopping term has norm $1/2$, and $\norm{D[A]^\dagger O}\le2\norm A^2\norm O$. A disjoint even hopping term commutes with $A$, including odd $A$. The maximum displacement is $2r-1$, so the affected union lies in $S$ expanded by that distance on either side, of length $5r-2$.
\end{proof}

\begin{theorem}[Local approximation floor]\label{thm:error}
Let $N\ge6r$ be even and $0<b<b_r$. Suppose $\sigma$ is stationary for a generator admitting a centered interval-$r$ jump representation with nonzero dissipative part and either
\begin{equation}\label{eq:coherentclass}
[K_c,W_h]=0\quad\hbox{or}\quad[\sigma,W_h]=0.
\end{equation}
Then
\begin{equation}\label{eq:errorfloor}
\max_{B\text{ cyclic},\,|B|=5r-2}\norm{\sigma_B-\rho_{0,B}}_1
\ge\frac{\delta_{r,N}(b)}{rH_h(1+e^{2b})^r}.
\end{equation}
The same lower bound applies to the global trace norm. For an inhomogeneous bath it need not hold at every interval.
\end{theorem}
\begin{proof}
Write $\D_c=\sum_\alpha D[A_\alpha]$ for its centered dissipator. Condition~\eqref{eq:coherentclass} makes the coherent expectation at $\sigma$ zero. Stationarity gives $\Tr\sigma\D_c^\dagger W_h=0$. At $\rho_0$, the drift per site is at least $2\delta m_r\lambda$. If all relevant marginals differ by at most $\varepsilon$, Lemma~\ref{lem:activity} bounds the change of drift per site by $2rH_h\lambda\varepsilon$. Cancel the positive $\lambda$. Contractivity under restriction gives the global lower bound. Keeping the individual norms instead of their maximum also yields the corresponding jump-norm-weighted average bound.
\end{proof}

Define $\mathfrak G_r(H_0)$ to be the generators admitting an interval-$r$, centered-jump representation with coherent part exactly $H_0$. Infima below range over nonzero dissipators in this class and all their stationary states. Membership requires such a centered representation; setting $K=H_0$ in an uncentered formula is insufficient.

\begin{corollary}[Sharp high-temperature exponent]\label{cor:sharp}
For each fixed $r$, uniformly over even $N\ge6r$,
\begin{equation}\label{eq:minimax}
\inf_{\Lgen\in\mathfrak G_r(H_0),\,\Lgen(\sigma)=0}
\max_{|B|=5r-2}\norm{\sigma_B-\rho_{0,B}}_1
=\Theta_r(b^{2r-1})
\end{equation}
as $b\to0^+$.
\end{corollary}
\begin{proof}
The lower estimate follows from Theorem~\ref{thm:error}. For the upper estimate choose the unnormalized rates
\begin{equation}\label{eq:upperrates}
P_*(k)=p_D(2b\cos k),\quad Q_*(k)=p_D(-2b\cos k).
\end{equation}
They are strictly positive degree-$D$ trigonometric polynomials for small $b$. Fej\'er--Riesz factorization constructs centered linear filters on $r$ sites, with $K_c=H_0$. Their total rate tends to $2$; the mean-one normalization was used only to derive \eqref{eq:Eleading}. Their unique Gaussian stationary state has
\begin{equation}\label{eq:upperf}
\begin{gathered}
f_*(k)=\frac{P_*(k)}{P_*(k)+Q_*(k)},\\
\sup_k|f_*(k)-f(k)|=O_r(b^{2r-1}).
\end{gathered}
\end{equation}
Every entry of a fixed covariance block has the same uniform bound. The finite Majorana expansion of a Gaussian density matrix has Pfaffian coefficients, which are polynomials in its covariance entries. For fixed block size these polynomials are Lipschitz on the bounded covariance domain. Summing the finitely many monomial coefficients bounds the block trace norm by $O_r(b^{2r-1})$.
\end{proof}
This is optimality of an exponent, not of the constant. The upper bound is local and uniform in $N$; no uniform thermodynamic global trace-norm upper bound follows. Figure~\ref{fig:pade} displays the occupation approximation only, not a numerical trace-distance calculation.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{pade_error.pdf}
\caption{Maximum occupation error of the explicit Pad\'e rates \eqref{eq:upperrates} on a deterministic 1024-point angular grid. The slopes approach $1,3,5,7$ for $r=1,2,3,4$; line styles match Figure~\ref{fig:drift}. Corollary~\ref{cor:sharp} converts this construction to a fixed-window trace-norm upper bound analytically; the plot is not a global state-error estimate.}\label{fig:pade}
\end{figure}

For an unrestricted $K_c$, comparison with the full generator gives only the global estimate
\begin{equation}\label{eq:arbitraryerror}
\norm{\sigma-\rho_0}_1\ge
\frac{\delta I}{N^{-1}\norm{i[K_c,W_h]}_\infty+2rH_h\lambda}.
\end{equation}
Its lower bound can approach zero as coherent strength grows. It therefore does not yield the local, coherent-strength-independent estimate \eqref{eq:errorfloor}.

\subsection{The two-site witness at every temperature}
For $r=2$, $h=\cos3k$ requires no moment inversion. In fact
\begin{equation}\label{eq:twoalltemp}
\delta_{2,N}(b)=-\tfrac12\av{\cos3k\tanh(b\cos k)}>0
\end{equation}
for every $b>0$ and even $N\ge6$. To see this, let $v=\cos^2k$ and $g_b(v)=\tanh(b\sqrt v)/\sqrt v$, extended by $g_b(0)=b$. The function $g_b$ is strictly decreasing, while
\begin{equation}
\cos3k\tanh(b\cos k)=v(4v-3)g_b(v).
\end{equation}
The grid moments are $\av v=1/2$ and $\av{v^2}=3/8$. Under the probability measure weighted by $v$, the mean of $v$ is $3/4$. The displayed average is twice the covariance of $v$ with $g_b(v)$ under that measure, hence strictly negative. The support has at least two distinct positive values of $v$.

For $N\ge8$ the small-$b$ constant is $1/48$. At $N=6$, the third harmonic is Nyquist and the constant is $1/24$, so that case must not be substituted into the large-ring expansion. Partial fractions also give
\begin{equation}\label{eq:explicitdelta}
\delta_{2,N}(b)\ge\frac{b^3}{48}-\frac{b^5}{15}\ge\frac{b^3}{96},
\qquad b^2\le\frac{15}{96},\quad N\ge8.
\end{equation}
Indeed $|\tanh x-x+x^3/3|\le(2/15)|x|^5$, which follows by a positive remainder in \eqref{eq:tanhpartial}.

\section{Interacting XXZ continuation}\label{sec:interaction}
In units $t=1$, consider the even CAR ring
\begin{equation}\label{eq:xxz}
\begin{aligned}
H_u&=\sum_x h_x(u),\quad \rho_u=Z_u^{-1}e^{-bH_u},\\
h_x(u)&=-(c_x^\dagger c_{x+1}+c_{x+1}^\dagger c_x)\\
&\hspace{1em}+u(n_x-\tfrac12)(n_{x+1}-\tfrac12).
\end{aligned}
\end{equation}
An interacting target is not Gaussian, so Lemma~\ref{lem:gainloss} is not applied to it. Instead we transport both the free witness and the target, retaining an observable in the target's commutant. Integrability supplies the required conserved charge.

\subsection{Local charge identities on a CAR ring}
On a lifted finite interval, use the local Jordan--Wigner identification and write
\begin{equation}
h_x=-\tfrac12(X_xX_{x+1}+Y_xY_{x+1})+\tfrac u4Z_xZ_{x+1}.
\end{equation}
Only even local spin expressions will be transported. Their CAR images do not depend on an arbitrary starting point of a Jordan--Wigner string to the left of their support.

\begin{lemma}[Periodizing a local even identity]\label{lem:periodize}
Let $h$ and $w$ be even densities on finite integer intervals $I_h,I_w$. Suppose the finite overlapping-commutator sum
\begin{equation}\label{eq:localquotient}
F=\sum_{d:\,(d+I_h)\cap I_w\ne\varnothing}[h_d,w]
\end{equation}
is zero modulo translations of local monomials. Let $R$ bound the lengths of $I_h$, $I_w$, and every interval $(d+I_h)\cup I_w$ in this sum, before multiplication, monomial reduction, or cancellation. In particular, $R=|I_h|+|I_w|-1$ is sufficient. Transport the densities to the CAR algebra on lifted intervals. On a CAR ring with $N>R$,
\begin{equation}
\left[\sum_x\tau_xh,\sum_x\tau_xw\right]=0,
\end{equation}
where $\tau_x$ translates CAR generators cyclically.
\end{lemma}
\begin{proof}
The even local Jordan--Wigner map preserves multiplication and commutators and commutes with interval translation. To make ``zero modulo translations'' explicit, choose a representative $M_\gamma$ for each translation orbit of local monomials and write the finite sum $F=\sum_{\gamma,a}f_{\gamma,a}\tau_aM_\gamma$. The hypothesis is $\sum_af_{\gamma,a}=0$ for each orbit. Ring summation gives
\begin{equation}
\sum_x\tau_xF=\sum_\gamma\left(\sum_af_{\gamma,a}\right)\sum_x\tau_xM_\gamma=0.
\end{equation}
The size condition applies to the densities and both ordered products in each overlapping commutator, including products whose coefficients later cancel. Thus their interval embeddings identify no distinct sites. It also ensures that each ring overlap has a unique overlapping lift relative to $I_w$. Expanding the commutator of the two ring sums gives precisely $\sum_x\tau_xF$; disjoint even terms commute. Bounding only the support of the reduced or cancelled $F$ would not justify this step. This proves the claim without introducing a weighted finite-ring boost.
\end{proof}
This construction uses the cyclic CAR automorphism. It does not identify the ordinary periodic spin Hamiltonian with the same periodic fermion Hamiltonian in both parity sectors. The latter shortcut gives an incorrect boundary convention.

\subsection{An explicit fourth-charge witness}
A normalization of the known fourth XXZ charge~\cite[Sec.~5.3]{grabowski}, with an energy term subtracted, has density
\begin{equation}\label{eq:fourth}
\begin{aligned}
w_x(u)={}&-\tfrac12[h_x,[h_{x+1},h_{x+2}]]\\
&+\tfrac u8\sum_{a=X,Y,Z}a_xa_{x+2}
+\left(\tfrac{u^3}{32}-\tfrac u8\right)Z_xZ_{x+1},\\
W_u={}&\sum_xw_x(u).
\end{aligned}
\end{equation}
With the coupling conventions $\lambda_x=\lambda_y=-1/2$, $\lambda_z=u/4$, this is $2H_4-H_u/2$ in the notation of that source. Appendix~\ref{app:charge} lists the finite polynomial density so the normalization is checkable.

Its overlapping commutator is zero modulo translations. Lemma~\ref{lem:periodize} therefore gives, for even $N\ge8$,
\begin{equation}\label{eq:chargecommute}
[H_u,W_u]=[\rho_u,W_u]=0,\qquad
W_0=\sum_k\cos3k\,n_k.
\end{equation}
The coefficient sum bounds the density deformation by
\begin{equation}\label{eq:Au}
\norm{w_x(u)-w_x(0)}_\infty\le A(u):=\tfrac32|u|+\tfrac18u^2+\tfrac1{32}|u|^3.
\end{equation}
At most five translates of a four-site interval meet an adjacent pair. Thus for a centered two-site jump $A$,
\begin{equation}\label{eq:chargechange}
\norm{D[A]^\dagger(W_u-W_0)}_\infty\le10A(u)\norm A_\infty^2.
\end{equation}

Let $\varepsilon_8(u)=\max_{|B|=8}\norm{\rho_{u,B}-\rho_{0,B}}_1$ and $m_2=(1+e^{2b})^{-2}$. Comparing the charge drift at $(\rho_u,W_u)$ with that at $(\rho_0,W_0)$ gives
\begin{equation}\label{eq:kappa}
\begin{aligned}
\Tr\rho_uD[A]^\dagger W_u&\ge\kappa_N(b,u)\norm A_\infty^2,\\
\kappa_N(b,u)&=2\delta_{2,N}(b)m_2-4\varepsilon_8(u)-10A(u).
\end{aligned}
\end{equation}
The factor $4$ is the two-site case of Lemma~\ref{lem:activity}. The comparison is local even though the Gibbs states act on the full ring.

\begin{theorem}[Two-site interacting obstruction]\label{thm:twointeract}
For even $N\ge8$, if $\kappa_N(b,u)>0$, exact stationarity of $\rho_u$ under a generator with single-site or adjacent-pair CAR jumps forces every jump to be scalar, for arbitrary Hermitian $K$.
\end{theorem}
\begin{proof}
For every $K$, $\Tr\rho_u i[K,W_u]=0$ by \eqref{eq:chargecommute}. Scalar offsets in jumps contribute only commutators as in \eqref{eq:centering}, whose expectation also vanishes. Sum \eqref{eq:kappa} over the centered parts of all jumps. Stationarity makes the sum zero, while strict positivity forces every centered part to vanish.
\end{proof}

\subsection{A uniform interaction interval}
The response input is the high-temperature generalized-covariance theorem for fermionic Gibbs states~\cite[Theorem~4, Eq.~(33)]{kliesch}. For a local observable $O$,
\begin{equation}\label{eq:response}
\begin{gathered}
\partial_u\Tr(\rho_u O)=-b\sum_x\int_0^1\Cov_{\rho_u}^{s}(O,v_x)\,\dd s,\\
v_x=(n_x-\tfrac12)(n_{x+1}-\tfrac12),
\end{gathered}
\end{equation}
where $\Cov_\rho^s(A,B)=\Tr(\rho^sA\rho^{1-s}B)-\Tr(\rho A)\Tr(\rho B)$. Exponential decay of this generalized covariance, rather than just equal-time covariance, makes the bond sum bounded uniformly in $N$. Applying the bound to even observables suffices, since the state difference is even.

Along $|u|\le u_0$, let $J=1+u_0/4$ and use the safe one-dimensional growth constant $\alpha=2e$. One sufficient high-temperature condition is
\begin{equation}\label{eq:clustq}
q=\alpha e^{2bJ}(e^{2bJ}-1)<1.
\end{equation}
Here $q=e^{-1/\xi}$ in the notation of Ref.~\cite{kliesch}, with $J$ a uniform upper bound along the interaction path. Fix an eight-site cyclic window $B$ and an even observable $O$ supported in $B$. The bond perturbation satisfies $\norm{v_x}=1/4$. Schatten H\"older bounds both terms in the covariance separately, giving
\begin{equation}\label{eq:nearCov}
|\Cov_{\rho_u}^{s}(O,v_x)|\le2\norm O\norm{v_x}=\tfrac12\norm O.
\end{equation}
Let $d(B,\{x,x+1\})$ denote the shortest interaction-graph distance between the window and the bond, with distance zero when they overlap. Choose an integer $L\ge1$ such that $2q^L/(1-q)\le\ln3$. Each bond has at most two boundary edges, so the boundary minimum $a=\min\{|\partial\operatorname{supp}O|,|\partial\operatorname{supp}v_x|\}$ in the cited theorem is at most two. Its threshold is therefore satisfied at every distance $d(O,v_x)\ge L$. Equation~(33) there specializes to
\begin{equation}\label{eq:farCov}
\begin{aligned}
|\Cov_{\rho_u}^{s}(O,v_x)|
&\le G\norm O\norm{v_x}\,q^{d(O,v_x)}\\
&\le\tfrac G4\norm O\,q^{d(B,\{x,x+1\})},\\
G&=\frac8{\ln3(1-q)}.
\end{aligned}
\end{equation}
The zero-boundary case is harmless: a scalar $O$ has zero covariance, while a full-ring support has no distant bonds. At most $10+2L$ bonds lie at distance less than $L$ from $B$, a deliberately loose count valid also for short rings. There are at most two bonds at each positive distance, one in each direction, until the tails meet. Combining \eqref{eq:nearCov} and \eqref{eq:farCov} yields
\begin{equation}\label{eq:Covsum}
\sum_x|\Cov_{\rho_u}^{s}(O,v_x)|
\le\norm O\left[\frac{10+2L}{2}+\frac G2\sum_{d=L}^{\infty}q^d\right].
\end{equation}
Integrate \eqref{eq:response} along the path from $0$ to $u$. Trace-norm duality, restricted to even observables because both reduced states are even, then gives
\begin{equation}\label{eq:C8}
\begin{aligned}
\varepsilon_8(u)&\le bC_8|u|,\\
C_8&=\frac{10+2L}{2}+\frac G2\frac{q^L}{1-q}.
\end{aligned}
\end{equation}
Small rings have fewer distant bonds. Equations~\eqref{eq:explicitdelta} and~\eqref{eq:C8} make \eqref{eq:kappa} positive on a nonempty interval uniform in even $N\ge8$ for each fixed sufficiently small $b>0$. These constants are conservative.

For a concrete specialization take $b=1/20$, $u_0=1/10$ and $L=6$. Rational bounds give $q<2/3$, $C_8<1147/81<15$, $\delta_{2,N}\ge1/768000$, and $m_2>81/361$. Consequently, for
\begin{equation}\label{eq:explicitinterval}
|u|\le2\times10^{-8},\qquad N\ge8\text{ even},
\end{equation}
$\kappa_N>2.24\times10^{-7}$. The rational scalar inequalities are reproducible, but the clustering theorem remains an external input. This tiny interval establishes nonemptiness and size uniformity; it is not a useful practical interaction threshold.

\subsection{Each fixed range}
The extension to each fixed range uses the all-order hierarchy as a separate input. Grabowski and Mathieu provide local polynomial charge densities and the XX ladder relation~\cite[Secs.~2--3, 5.3, 6.2]{grabowski}. At zero interaction the even charges have a same-parity triangular expansion in odd-distance hopping charges with nonzero top coefficient. We record the consequence needed here.

\begin{lemma}[Normalized hierarchy]\label{lem:hierarchy}
For each fixed $j\ge1$, the established XXZ hierarchy supplies a Hermitian even polynomial density of interval length at most $2j$ whose CAR ring sum $R_{2j}(u)$ satisfies
\begin{equation}\label{eq:Rcharge}
[H_u,R_{2j}(u)]=0,\qquad
R_{2j}(0)=\sum_k\cos((2j-1)k)n_k,
\end{equation}
on rings longer than the corresponding local commutator span. Additive scalar charges can be removed.
\end{lemma}
\begin{proof}
Let $\widetilde R_{2j}(u)$ be the even local charges of the cited hierarchy. Their zero-interaction expansion has the form $\sum_{s\le j}t_{js}C_{2s-1}$, where $C_\ell=\sum_k\cos(\ell k)n_k$ and $t_{jj}\ne0$. The nonzero top coefficient follows iteratively from the XX boost relation (6.12) in Ref.~\cite{grabowski}; (6.13)--(6.14) give the triangular relation. Normalize recursively by
\begin{equation}
R_{2j}(u)=\frac{\widetilde R_{2j}(u)-\sum_{s<j}t_{js}R_{2s}(u)}{t_{jj}}.
\end{equation}
All coefficients here are constants fixed at $u=0$; there is no division by $u$ or by a function that vanishes there. Polynomial dependence and the maximum support are preserved. Local conservation is an identity modulo translations of the densities. Transporting that identity by Lemma~\ref{lem:periodize} gives the CAR ring assertion. The hierarchy itself is a cited input, not proved by finite-order numerical tests.
\end{proof}

For fixed $r$, form
\begin{equation}\label{eq:Wr}
W_{r,u}=\sum_j a_j(b,N)R_{\ell_j+1}(u).
\end{equation}
The coefficient bound in Theorem~\ref{thm:witness} and the finitely many polynomial densities give a uniform density-deformation bound $B_{r,b}(u)=O_{r,b}(|u|)$. Each density has length at most $2r$; at most $3r-1$ translates meet an interval-$r$ jump. The same three-term comparison gives
\begin{equation}\label{eq:generalinteract}
\begin{aligned}
\Tr\rho_uD[A]^\dagger W_{r,u}\ge
\big[&2\delta_{r,N}m_r-2rH_h\varepsilon_{5r-2}(u)\\
&-2(3r-1)B_{r,b}(u)\big]\norm A_\infty^2.
\end{aligned}
\end{equation}
The response estimate bounds $\varepsilon_{5r-2}(u)\le bC_{5r-2}|u|$ with $C_{5r-2}$ independent of $N$ at high temperature.

\begin{theorem}[Fixed-range XXZ continuation]\label{thm:allrange}
For every fixed $r\ge1$, there is $b'_r>0$ such that for each $0<b<b'_r$ there is $u_*(r,b)>0$ with the following property. On every even CAR ring with $N\ge6r$, a target \eqref{eq:xxz} with $|u|<u_*(r,b)$ cannot be stationary under a nonzero dissipator represented by interval-$r$ jumps, even with arbitrary Hermitian coherent $K$.
\end{theorem}
\begin{proof}
Choose $b'_r$ for both the free-witness theorem and the high-temperature response input. The positive first term in \eqref{eq:generalinteract} has a positive infimum over the allowed $N$; both losses tend uniformly to zero as $u\to0$. The bracket is positive on a common interaction interval. Since $[\rho_u,W_{r,u}]=0$, remove scalar offsets and sum the strict inequalities exactly as in Theorem~\ref{thm:twointeract}. The size restriction covers the witness and marginal intervals, and the hierarchy densities of length at most $2r$ and commutators of length at most $2r+1$.
\end{proof}
The order of quantifiers is essential. The radius may shrink with $r$, and no uniform-in-$r$ lower bound is supplied. Thus this theorem does not imply extensive required support at a fixed nonzero interaction. Generic integrability-breaking interactions and arbitrary temperatures are outside this size-uniform result. The separate finite-size result below has different hypotheses and does not enlarge this theorem's quantifiers.

An interacting approximation floor follows from \eqref{eq:kappa} only when the centered coherent part commutes with $W_u$, or the stationary state itself commutes with $W_u$. In that class the bound is $\max_{|B|=8}\norm{\sigma_B-\rho_{u,B}}_1\ge\kappa_N/(4+10A(u))$. Target commutation alone gives no unrestricted-$K$ approximation theorem.

\section{A finite-size extension beyond the XXZ charge}\label{sec:polynomial}
The local XXZ hierarchy is sufficient for the preceding continuation, but a finite-dimensional witness need not be a short conserved density. We now use a polynomial of the actual target Hamiltonian. The commutation mechanism is elementary; the nontrivial ingredient is strict positivity on the entire supported noise cone at an explicitly certified target.

On the eight-site CAR ring define
\begin{equation}\label{eq:Hstar}
\begin{aligned}
H_*={}&-\sum_x(c_x^\dagger c_{x+1}+c_{x+1}^\dagger c_x)\\
&+\tfrac12\sum_x(n_x-\tfrac12)(n_{x+1}-\tfrac12)\\
&+\tfrac1{10}\sum_x(n_x-\tfrac12)(n_{x+2}-\tfrac12),
\qquad \rho_*=Z_*^{-1}e^{-H_*}.
\end{aligned}
\end{equation}
All indices are cyclic CAR indices. The coefficient $1/10$ is part of the certified base Hamiltonian, not a small perturbation parameter in the theorem below. Define
\begin{equation}\label{eq:polyQ}
\begin{gathered}
Q(H)=\sum_{k=1}^4a_kT_k(H/9),\\
(a_1,a_2)=(-938139,-1000000)/10^6,\\
(a_3,a_4)=(-352015,-256109)/10^6,
\end{gathered}
\end{equation}
where $T_k$ are the Chebyshev polynomials. For every Hermitian $H$, $Q(H)$ is Hermitian and commutes with $H$ and its Gibbs state. No eigenvector continuation or spectral nondegeneracy is required.

Let $F_1,\ldots,F_{15}$ be the real unitary Majorana-monomial basis specified in \eqref{eq:certbasis}, and set
\begin{equation}\label{eq:newM}
(M_*)_{ij}=\Tr e^{-H_*}\left(F_i^\dagger Q(H_*)F_j
-\tfrac12\{F_i^\dagger F_j,Q(H_*)\}\right).
\end{equation}
These non-Hermitian basis elements span the full centered two-site CAR algebra over $\C$. For $A=\sum_i z_iF_i$, the drift is $z^*M_*z/Z_*$. Thus positivity tests arbitrary complex nonlinear combinations, rather than a list of selected jumps.

\begin{theorem}[Certified eight-site obstruction]\label{thm:finitepoly}
For the target \eqref{eq:Hstar},
\begin{equation}\label{eq:newmargin}
M_*\succ\tfrac1{200}I_{15},\qquad Z_*<2000,
\qquad Z_*^{-1}M_*\succ\tfrac1{400000}I_{15}.
\end{equation}
If $\rho_*$ is stationary for a GKSL representation with jumps on individual sites or adjacent CAR pairs, every jump in that representation is scalar. The coherent Hamiltonian $K$ is arbitrary.
\end{theorem}
\begin{proof}
The exact arithmetic establishing \eqref{eq:newmargin} is detailed below. CAR translation carries the form to all eight adjacent patches, including the wrapped pair. Since $[\rho_*,Q(H_*)]=0$, arbitrary coherent drift and scalar-offset contributions have zero expectation. Summing the strictly positive centered-jump forms in a stationary generator forces every centered coefficient vector to vanish, as in Theorem~\ref{thm:twointeract}.
\end{proof}

\subsection{Exact certificate and independent reconstruction}
Construct $H_{40}=40H_*$ by the occupation-bit CAR action. Its hopping coefficient is $-40$, nearest density coefficient is $5$ on $Z_xZ_{x+1}$, and next-nearest coefficient is $1$ on $Z_xZ_{x+2}$. Equation~\eqref{eq:polyQ} is an integer matrix divided by $10^6 360^4$. An arbitrary-precision polynomial reconstruction checks every entry and the commutator exactly; this also excludes silent fixed-width integer overflow.

A backward Horner recurrence evaluates the degree-80 Taylor polynomial $P_{80}(H_*)$ with denominator $40^{80}80!$. All 225 entries of the resulting $M_{80}$ are integer ratios. Exact rational LDL$^{\mathrm T}$ factorization of $100M_{80}-I$ has fifteen positive pivots and reconstructs every entry. Hence $M_{80}\succ I/100$.

The measured absolute row sum of $H_{40}$ is $352$, so $\norm{H_*}\le8.8<10$. With $e<3$, Taylor's theorem gives
\begin{equation}\label{eq:newrem}
R:=\norm{e^{-H_*}-P_{80}(H_*)}
\le3^{10}\frac{10^{81}}{81!}.
\end{equation}
If $B_*$ is the exact absolute-row bound on $Q(H_*)$, then
\begin{equation}
\norm{M_*-M_{80}}\le15\cdot256\cdot2B_*R
<9.23\times10^{-32}<\tfrac1{200}.
\end{equation}
The bound uses the unitarity of each $F_i$ and a 15-entry row sum. The rational inequality $\Tr P_{80}(H_*)+256R<2000$ bounds $Z_*$. This proves \eqref{eq:newmargin} without a floating-point positivity decision.

Two complementary cross-checks are retained. The first verifies the tensor-product CAR Hamiltonian and reproduces all 225 form numerators by signed-permutation trace contractions; for the new certificate it also uses backward Horner evaluation. A separate standalone implementation constructs occupation-state actions, uses a forward Taylor recurrence and the full anticommutator, and independently reproduces every numerator and all fifteen LDL pivots. It also checks cyclic CAR translation, including the fermion sign. The inherited certificate's earlier physical-operator provenance gate is separately closed in Appendix~\ref{app:certificate}. These are computational certificates with analytic error bounds, not proof-assistant verification of the 256-dimensional matrices.

For comparison, the inherited XXZ fourth charge $W_{1/2}$ no longer commutes with $H_*$. Exact arithmetic gives 2112 nonzero entries in the commutator $[40H_*,256W_{1/2}]$. The added interaction therefore breaks that conservation law. We do not infer the absence of every possible integrable structure from this calculation.

\subsection{An explicit finite perturbation ball}
The polynomial construction gives openness without choosing eigenvectors. In monomial form, $Q(H)=\sum_{j=0}^4p_jH^j$, where
\begin{equation}\label{eq:polycoeff}
\begin{aligned}
p_0&=\frac{743891}{1000000},&p_1&=\frac{19651}{1500000},\\
p_2&=\frac{6109}{10125000},&p_3&=-\frac{70403}{36450000},\\
p_4&=-\frac{256109}{820125000}.&&
\end{aligned}
\end{equation}
The constant term has no dissipative effect. On the Hermitian norm ball of radius 10,
\begin{equation}\label{eq:polybudgets}
\begin{aligned}
\norm{Q(H)}&\le B:=\sum_j|p_j|10^j<6,\\
\norm{Q(H)-Q(H')}&\le L\norm{H-H'},\\
L&:=\sum_{j\ge1}j|p_j|10^{j-1}<2.
\end{aligned}
\end{equation}
The noncommutative telescoping formula for $H^j-(H')^j$ proves the second line. Both scalar inequalities are exact rational checks.

\begin{theorem}[Finite-dimensional robustness]\label{thm:finiteball}
Let $E$ be any even Hermitian operator on this eight-site Fock space, with
\begin{equation}\label{eq:epsilonball}
\norm E\le\frac1{400000000}.
\end{equation}
Set $H=H_*+E$ and $\rho=Z^{-1}e^{-H}$. Every stationary GKSL representation with single-site or adjacent-two-site CAR jumps has only scalar jumps, even with arbitrary coherent $K$. The perturbation need not be local or translation invariant.
\end{theorem}
\begin{proof}
All interpolating Hamiltonians have norm below 10. Duhamel differentiation, Schatten H\"older, and trace-norm duality give
\begin{equation}\label{eq:globalresponse}
\norm{\rho-\rho_*}_1\le2\norm E.
\end{equation}
Indeed, the derivative of the expectation of a fixed norm-one Hermitian observable is a generalized covariance with $E$, integrated over $s\in[0,1]$. Each of its two terms has magnitude at most $\norm E$; integrate along $H_*+tE$. No gap or thermodynamic estimate enters.

For a centered supported $A=\sum_i z_iF_i$, $\norm{D[A]^\dagger X}\le2\norm A^2\norm X$. Equations~\eqref{eq:polybudgets}--\eqref{eq:globalresponse} imply
\begin{equation}\label{eq:finitecompare}
\begin{aligned}
&\left|\Tr\rho D[A]^\dagger Q(H)-\Tr\rho_*D[A]^\dagger Q(H_*)\right|\\
&\hspace{1em}\le(4B+2L)\norm E\norm A^2
\le420\norm E\sum_i|z_i|^2.
\end{aligned}
\end{equation}
The last step uses $\norm A\le\sum_i|z_i|\le\sqrt{15}(\sum_i|z_i|^2)^{1/2}$. Hence the local quadratic-form margin is greater than
\begin{equation}\label{eq:ballmargin}
\frac1{400000}-\frac{420}{400000000}
=\frac{29}{20000000}>\frac1{800000}.
\end{equation}
This estimate holds for every patch of the unperturbed ring and is uniform over their unitary bases. The perturbed target need not have translation symmetry. Since $Q(H)$ commutes exactly with the perturbed target, centering and arbitrary coherent cancellation complete the proof.
\end{proof}
The evenness of $E$ keeps the fermionic target physical; the matrix inequalities themselves do not need parity. The small radius proves explicit finite-dimensional openness. It is not a useful engineering tolerance or a size-independent interaction interval.

\subsection{Boundary of the new result}
This witness is a global polynomial, not a short-density charge with a size-uniform norm. The same fixed polynomial already has a negative form eigenvalue at $N=10$, $u=1/2$, next-neighbor coefficient $1/10$, and $b=1$. Figure~\ref{fig:finiteboundary} displays additional fixed-witness diagnostics. Their failure is not construction of a local thermalizer, and their success away from the certified point is not an interval proof.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{finite_boundary.pdf}
\caption{Limits of the fixed polynomial witness in \eqref{eq:polyQ}. Minimum normalized two-site form eigenvalue on $N=8$ as the next-neighbor interaction $\lambda$ varies, with $u=1/2$ and $b=1$. The square marks the exactly certified point $\lambda=1/10$; other points are floating diagnostics. The inset compares $N=8$ and $N=10$ at that point. Negative values reject this witness only.}\label{fig:finiteboundary}
\end{figure}

An optional approximation consequence has narrower control scope. If a stationary comparison state $\sigma$ commutes with $Q(H)$, or the coherent Hamiltonian after centering jumps commutes with $Q(H)$, a nonzero centered dissipator satisfies
\begin{equation}\label{eq:newerror}
\norm{\sigma-\rho}_1>\frac1{144000000}.
\end{equation}
Use the margin $1/800000$, the bound $\norm{Q(H)}<6$, and $\norm A^2\le15\sum_i|z_i|^2$ in the drift comparison. This is a full-state bound, not a local-window bound and not an unrestricted-$K$ approximation theorem. It is a corollary of the finite certificate, not a separate claimed mechanism.

\section{Relation to existing frameworks}\label{sec:related}
For a state $\rho$ and Hermitian witness $W$, define $q(A)=\Tr\rho D[A]^\dagger W$. If a local channel has Kraus operators $A_j$ in the allowed CAR algebra, trace preservation gives
\begin{equation}\label{eq:passivity}
\Tr\rho(\Phi^\dagger(W)-W)=\sum_jq(A_j).
\end{equation}
Therefore $q\ge0$ on the entire local operator space implies CP-local passivity for that state/observable pair. Conversely, differentiating passivity of the local semigroup $e^{tD[A]}$ at zero gives $q(A)\ge0$. This is precisely the mechanism characterized in Ref.~\cite{alhambra}, applied to the specified CAR subalgebra. Strict positivity modulo scalars makes the identity channel rigid. Our work supplies particular short-density witnesses and quantified margins for this mechanism.

When $[\rho,W]=0$, every coherent contribution has zero expectation. This is one direction of the general stabilizability criterion~\cite{linowski}, which includes degenerate target eigenspaces. The present charge separates an entire allowed dissipator cone, without asserting that coherent control is irrelevant away from the target.

Frustration-free quasi-local stabilization has a distinct requirement that each local term fix the target~\cite{johnson}. Theorem~\ref{thm:free} allows cancellation among overlapping terms and requires only stationarity, not attraction. Boundary-factor obstructions~\cite{carlen} also address a different noise domain; their one-factor hypothesis cannot be applied separately to every jump in an arbitrary stationary sum.

Thermalization and local conservation have been studied through positive Kossakowski matrices and semidefinite programs~\cite{tupkary,sarma}. In particular, Sarma et al. report successful equilibrium semidefinite programs in a perturbative leading-order setting when the bath-connected operator block spans the system, including tested unequal bath strengths~\cite[Sec.~VII.C]{sarma}. This is neither an all-qubit no-go nor an exact all-size thermalization theorem. Their operator domain and approximation target differ from exact stationarity with individually bounded CAR-interval jumps. Residual-to-state-error inequalities also have predecessors there; our quantitative distinction is the size-uniform local exponent with a matching finite-range construction in the centered class.

Several positive constructions are consistent with our results. The XX/XXZ example of Sun and Chen has an effective Gibbs Hamiltonian given by total magnetization, rather than hopping energy~\cite{sun}. Exact quasi-local samplers may use spatial tails~\cite{bergamaschi}; a non-CP auxiliary generator used in a proof of locality does not satisfy our jump hypothesis. Modular-annihilator parent constructions distinguish a positive sum-of-squares Hamiltonian from a physical Lindbladian, and controlled finite-neighborhood truncations retain nonzero error~\cite{yi}. Generalized local operations in Ref.~\cite{tabanera} permit transition amplitudes depending on the whole system. Neither ``finite sum'' nor such generalized locality means individually compact CAR support.

These comparisons delimit the result; they are not an exhaustive historical priority determination. Earlier CAR dynamical-semigroup literature remains a relevant comparison for the weaker single-target replacement theorem, not only for a stronger Gaussian tangent claim.

\section{Conclusions and scope}\label{sec:conclusion}
Positive microscopic noise intensities impose stationarity constraints even when the dynamics does not preserve Gaussian states. For a dispersive free Gibbs target, interval support bounds their Fourier degree even for arbitrary nonlinear jumps. This yields a finite-ring obstruction and a same-range linear realization for the corresponding Gaussian stationary-reachability problem.

At high temperature a finite-range charge also measures all centered local noise directions. Within the centered coherent class, its drift produces a local error exponent $2r-1$, matched by finite-range Pad\'e rates. The exact and approximate results have different coherent-control hypotheses, and the distinction is necessary to the argument.

The XXZ extension uses established integrable charges to preserve target commutation while the state changes. Its interaction radius is uniform in size for each fixed range, but not known uniformly in range. The finite polynomial certificate adds an eight-site target with next-neighbor density interaction and a rigorously open perturbation neighborhood. It no longer needs a nontrivial local XXZ charge, but the same fixed witness fails at ten sites. A size-uniform nonintegrable theorem, moderate-coupling all-size obstruction, mixing-time bound, spin-local theorem, or ancilla-assisted preparation bound remains open. Scoped Lean results below verify parts of the finite algebra and inference logic, not these complete physical theorems.

\section{Verification and data availability}\label{sec:verification}
The editable package preserves the Original--DRE2 archives and the later refined manuscript byte for byte, alongside DRE3 calculations, all exact certificate data, diagnostic scans, source inspection register and primary-source PDFs. Figure programs and CSV data are retained. The finite fourth-charge algebra and inherited uniform-coupling arithmetic remain available. Historical source claims are not silently rewritten.

Twelve Lean modules verify scoped finite algebra and inference results: trace cyclicity and target-commutant cancellation; general complex scalar-gauge cancellation; polynomial commutation; noncommutative power-error recursion; sum-of-positive-cones rigidity; perturbation transfer; exact rational budgets; certificate/remainder normalization; and the additional coherent-drift hypothesis needed for a stationary-state error bound. The final bridge theorem exposes its physical inputs as hypotheses. Compilation and theorem-dependency audits are retained with the exact toolchain identifiers.

The CAR representation, the complete 225-entry certificates, Gibbs-response estimate, exponential remainder analysis, Fourier zero count and all-order XXZ hierarchy are not proved in Lean. Exact Python certificates, independent implementation checks, analytic proofs and cited theorem inputs are separate evidence classes. Neither passing a build nor reconstructing a saved matrix establishes historical novelty. The polynomial witness is an explicit application of established CP-local passivity and coherent-stabilizability ideas to a certified target outside the inherited charge construction.

\appendix
\section{The explicit charge density}\label{app:charge}
The following Pauli words occupy four consecutive lifted sites, with $I$ denoting identity. They expand \eqref{eq:fourth} and specify its normalization completely.
\begin{center}\small
\begin{tabular}{@{}p{0.64\columnwidth}r@{}}\toprule
Words & Coefficient\\\midrule
$XZZX,\ YZZY$ & $1/4$\\
$XZXZ,\ XYXY,\ YZYZ,$ &\\[-2pt]
$YXYX,\ ZYZY,\ ZXZX$ & $u/8$\\
$XYYX,\ YXXY$ & $-u/8$\\
$ZYYZ,\ ZXXZ$ & $u^2/16$\\
$XIXI,\ YIYI,\ ZIZI$ & $u/8$\\
$ZZII$ & $u^3/32-u/8$\\\bottomrule
\end{tabular}
\end{center}
Using $XY=iZ$ and cyclic permutations, expand $\sum_{d=-1}^3[h_d,w_0]$ and collect words after shifting their leftmost nonidentity site to zero. The coefficient of every translation orbit is the zero polynomial in $u$. The supplied symbolic program performs exactly these additions and multiplications, and its replay returns zero residual orbits. The overlap span is at most five sites, so Lemma~\ref{lem:periodize} applies for the sizes used in Section~\ref{sec:interaction}. At $u=0$ the first row is the third-neighbor hopping density; the other rows give the bound $A(u)$ in \eqref{eq:Au}. The fourth charge and its integrable origin are credited to Ref.~\cite{grabowski}.

\section{A separate eight-site certificate}\label{app:certificate}
This appendix describes independently replayed exact-arithmetic evidence at $N=8$, $b=1$, and $u=1/2$. It is not part of the uniform small-interaction theorem. Choose
\begin{equation}\label{eq:certQ}
Q=W_{1/2}+\tfrac18H_{1/2}.
\end{equation}
The ordered basis in the supplied certificate is fixed by binary digits $b_j\in\{0,1\}$:
\begin{equation}\label{eq:certbasis}
\begin{aligned}
g_0&=c_0+c_0^\dagger,&g_1&=c_0-c_0^\dagger,\\
g_2&=c_1+c_1^\dagger,&g_3&=c_1-c_1^\dagger,\\
F_i&=\prod_{j=0}^3g_j^{b_j},&i&=\sum_{j=0}^3 2^j b_j\in\{1,\ldots,15\}.
\end{aligned}
\end{equation}
Products are in increasing $j$ order, with no additional phase; in particular $g_1,g_3$ are anti-Hermitian. These real unitary monomials are normalized-trace-orthonormal but need not be Hermitian. This convention is read directly from \texttt{exact\_operators}, lines 41--47, in the preserved file \texttt{DRE2/calculations/rational\_certificate.py}. It differs from the Hermitian phase convention in the separate floating-point diagnostic script. A centered jump is $A=\sum_i z_iF_i$ with arbitrary complex coefficients. The intended quadratic form is
\begin{equation}\label{eq:certM}
M_{ij}=\Tr e^{-H_{1/2}}\left(F_i^\dagger QF_j-\tfrac12\{F_i^\dagger F_j,Q\}\right).
\end{equation}
If $M\succ0$, then $\Tr\rho D[A]^\dagger Q=z^*Mz/Z>0$ for every nonscalar local direction. A real symmetric positive matrix suffices for complex $z$; there is no restriction to real noise. CAR translation carries the form to wrapped pairs as well.

The supplied construction forms integer matrices $H_8=8H_{1/2}$ and $V=256Q$, checks their commutator, and substitutes the Taylor polynomial
\begin{equation}
P_{64}(H)=\sum_{k=0}^{64}\frac{(-H)^k}{k!}
\end{equation}
for $e^{-H}$ in \eqref{eq:certM}. The resulting rational $M_{64}$ has common denominator $512\,8^{64}\,64!$. The saved factorization of $M_{64}-\I$ has fifteen positive rational LDL$^{\mathrm T}$ pivots and reconstructs every matrix entry exactly. The original later manuscript checked the saved matrix but left physical provenance open. In the present pass, the full $256$-dimensional construction and Taylor recurrence have been replayed. An independent Kronecker CAR construction, backward Horner recurrence and signed-permutation trace contraction reproduce all 225 matrix numerators exactly. All fifteen positive pivots agree. The earlier provenance qualification is therefore resolved at the computational-certificate level.

The supplied norm bounds are $\norm H\le9$ and $\norm Q\le2072/256$. Taylor's remainder and $e<3$ imply
\begin{equation}\label{eq:certrem}
\begin{aligned}
\norm{e^{-H}-P_{64}(H)}&\le3^9\frac{9^{65}}{65!},\\
\norm{M-M_{64}}&\le30\cdot2072\cdot3^9\frac{9^{65}}{65!}\\
&<1.575\times10^{-20}<\tfrac12.
\end{aligned}
\end{equation}
The second line uses dimension $256$, the two norm contributions in each form entry, and the $15$-entry row bound. The independently reconstructed operator-derived matrix therefore gives
\begin{equation}\label{eq:certconclusion}
M\succ\tfrac12\I,\qquad Z^{-1}M\succ\frac1{10077696}\I,
\end{equation}
using $Z\le256\,3^9$. Target commutation then removes arbitrary $K$ and scalar offsets exactly as before.

The operator-to-matrix correspondence is now independently reconstructed, while the historical source package remains unchanged. No proof assistant has checked this full certificate. The result establishes one finite point, not moderate-coupling positivity in the thermodynamic limit or a mixing rate.

\section{Reference inspection boundaries}\label{app:references}
The retained versions of the 17 primary sources are identified in the bibliography and accompanying hash manifest. Relevant statements and model domains were inspected; this does not constitute independent proof checking of every source. The all-order XXZ hierarchy and the generalized-covariance clustering theorem remain mathematical inputs. The access-gap entries in the accompanying \path{sources/primary_literature/SOURCE_INSPECTION.md} give bibliographic identifiers and access status for Davies (1977), Evans (1979, 1980, 1984), and Fannes--Rocca (1980). Their full texts were not retained or inspected for this comparison. They are not evidence of novelty or of absence of a predecessor. The appropriate remaining comparison is whether a prior result already gives the single-target same-range positive-rate reduction, even without a state-independent Gaussian tangent theorem.

{\small\setlength{\bibsep}{3pt plus 1pt}
}
\end{document}